\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,longtable,array,mathtools,microtype,hyperref}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{enumitem}
\usepackage{needspace}
\usepackage{xcolor}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdftitle={Hamilton-cycle weak saturation on even rectangular grids and width-five obstructions},pdfauthor={Robert Barritz}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}
\DeclareMathOperator{\wsat}{wsat}
\DeclareMathOperator{\cl}{cl}
\newcommand{\F}{\mathbb F_2}

\newcommand{\HH}{\mathsf H}
\newcommand{\VV}{\mathsf V}

\newcommand{\htm}[1]{\texttt{#1}}
\title{Hamilton-cycle weak saturation on even rectangular grids and width-five obstructions}
\author{Robert Barritz}
\date{Version 1 --- 22 October 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $H(r,c)=\wsat(P_r\square P_c,C_{rc})$, where a missing edge is added
only when it completes a spanning Hamilton cycle. We determine $H(r,c)$
for all even $r,c\ge2$. Writing $a=\min(r,c)$ and $b=\max(r,c)$, the value
is $3b-3$ when $a=2$ and $rc+3$ otherwise. In the second case we give
connected Hamilton-free optimal seeds and complete restoration orders
whose Hamilton witnesses form bases of a binary space of dimension
$(r-1)(c-1)-4$. The construction combines identity path substitutions,
exact graph-word identities and finitely specified boundary orders.
Width five behaves differently: we prove $H(R,5)=5R+4$ at
$R=6,8,10,12$, and $5R+3\le H(R,5)\le5R+4$ for every even $R\ge6$.
We also construct an infinite family of non-saturating seeds that meets
every Hamilton stopping set supported on two fixed four-row end caps.
The finite exclusions and uniform constructions have explicit exact
verification certificates and completeness arguments.
\end{abstract}

\section{Introduction and results}\label{sec:intro}

A spanning subgraph $S$ of a finite graph $G$ is \emph{weakly saturated}
with respect to a graph $F$ if the edges of $E(G)\setminus E(S)$ have an
ordering in which each edge completes a new copy of $F$ containing that
edge. The minimum seed size is $\wsat(G,F)$. We impose no connectedness,
minimum-degree or initial $F$-freeness condition in this minimization.
These can be additional properties of an attaining construction.

Write $G(r,c)=P_r\square P_c$, where $P_r$ has $r$ vertices. The vertex
set is $\{0,\ldots,r-1\}\times\{0,\ldots,c-1\}$, and adjacent vertices
differ by one in exactly one coordinate. All cycles are simple and need
not be induced. We study the Hamilton target $C_{rc}$ and put
\[
 H(r,c)=\wsat(G(r,c),C_{rc}),\qquad
 \mathcal U(r,c)=\langle\boldsymbol1_C:C\text{ Hamilton in }G(r,c)\rangle_{\F}.
\]
Here $\mathcal U(r,c)$ is the span of \emph{all} Hamilton cycles in edge
coordinates. A supplied family of witnesses need not span this space. A
\emph{witness} for restoring an edge $e$ is a Hamilton cycle whose
other edges are already present. Thus it certifies a specific next
step, rather than just the existence of a Hamilton cycle somewhere
in the host.

Weak saturation of cycles in grids is part of the broader setting of
Morrison, Noel and Scott~\cite{MNS}. Hamilton targets have an additional
global constraint: a local edge cannot be justified by a short cycle
within a newly attached rectangle. Every restoration needs one cycle
through all vertices. The proper-cycle tree constructions of~\cite{Proper}
therefore do not supply the Hamilton conclusion. The two-parameter
construction of~\cite{Odd} treats even $R\ge26$ and odd $n\ge15$.
The present even-by-even classification has a different parameter domain.

There are two distinct questions here. How sparse can a starting graph be
while still allowing every missing edge to be restored? And what can
prevent restoration even when the usual dimension bound allows it?
The even rectangles attain that bound. Width five shows why attainment
is an additional theorem, rather than a consequence of the dimension
calculation. For example, the $8\times5$ grid has 67 edges and its
Hamilton cycles span a space of dimension 24. Linear algebra therefore
requires at least $67-24=43$ seed edges, but the true minimum is 44.
The obstruction concerns the order in which cycles become available.

The proof follows this distinction. First we derive the dimension bound
from the geometry of a spanning cycle. Next we construct legal orders:
the width-four case gives a direct example, and larger cases replace
edges of known cycles by paths through added rows or columns. Finally,
we show how stopping sets detect a chronological obstruction that
dimension alone does not detect. The row encodings later in the paper
describe these graph operations; they introduce no different notion
of weak saturation.

\Needspace{10\baselineskip}
\begin{theorem}[Even rectangles]\label{thm:even}
Let $r,c\ge2$ be even integers, and put $a=\min(r,c)$ and $b=\max(r,c)$.
Then
\[
 H(r,c)=\begin{cases}3b-3,&a=2,\\rc+3,&a\ge4,\end{cases}
 \qquad
 \dim_{\F}\mathcal U(r,c)=\begin{cases}1,&a=2,\\(r-1)(c-1)-4,&a\ge4.\end{cases}
\]
Each minimum is attained by a connected, initially Hamilton-free seed.
The chronological witnesses of the displayed complete order form a basis
of the full Hamilton-cycle span.
\end{theorem}

In particular, four is the least \emph{even} integer $t\ge2$ such that
$H(r,c)=rc+3$ for all even $r,c\ge t$. The qualification on $t$ matters:
integer cutoffs three and four select the same even-dimensional domain.

Two of the constituent strip constructions have a larger domain.

\begin{theorem}[Narrow strips]\label{thm:narrow}
For every integer $R\ge3$, $H(R,4)=4R+3$ and $\dim \mathcal U(R,4)=3R-7$.
For every integer $R\ge6$, $H(R,6)=6R+3$ and $\dim \mathcal U(R,6)=5R-9$.
The constructions have connected Hamilton-free seeds and chronological
full-span bases. Both statements include odd $R$.
\end{theorem}

The first of these constructions is elementary and is given in full in
Section~\ref{sec:four}. The wider constructions use finite catalogues of
explicitly listed Hamilton cycles, together with a proof that specified
substitutions preserve their legality at every size.

\begin{theorem}[Width-five values and bounds]\label{thm:five}
For every even integer $R\ge6$ there is a connected Hamilton-free seed
on $G(R,5)$ with $5R+4$ edges and a complete order of $4R-9$ legal
Hamilton restorations. Consequently
\[
 5R+3\le H(R,5)\le5R+4.
\]
For $R\in\{6,8,10,12\}$ the upper bound is exact. At these four heights
the full Hamilton-span dimensions are $16,24,32,40$, respectively.
Each optimal order has one fewer witness than the corresponding dimension.
\end{theorem}

Thus the standard binary Hamilton-span lower bound is not always attained.
This is a statement about that particular bound, rather than a limitation
of all possible linear-algebraic lower-bound methods. Broader failures
of linear-algebraic bounds for weak saturation were studied by
Terekhov and Zhukovskii~\cite{TZ}; our statement concerns the specific
binary Hamilton-span bound on these grid hosts.

A nonempty edge set $T\subseteq E(G)$ is \emph{Hamilton stopping} if no
Hamilton cycle meets $T$ in exactly one edge. Every completing seed must
meet every stopping set. A stopping set is \emph{avoidable} if some
Hamilton cycle is disjoint from it. Boundary-supported stopping sets are attractive
because they have small projections. The next theorem describes an
obstruction to using only two such projections.

\begin{theorem}[End-cap tests are insufficient]\label{thm:caps}
On width-five grids there are explicit connected Hamilton-free seeds
$S_R$ of size $5R+3$, for every even $R\ge6$, with exactly one legal
first addition and no legal addition thereafter. For every even $R\ge10$,
$S_R$ nevertheless meets every Hamilton stopping set supported on the
union of the two designated four-row end caps. For every even $R\ge8$,
adjoining any one missing edge to this particular $S_R$ still does not
produce a weakly saturated seed.
\end{theorem}

The final assertion concerns the displayed family. It is compatible with
the successful $5R+4$ seeds in Theorem~\ref{thm:five}, which are different
seeds. We give explicit interior stopping sets detecting this family in
Section~\ref{sec:interior}.

Our proof separates three tasks. Face coordinates give a lower bound for
\emph{every} competing seed. Identity path substitutions and graph-word
equalities supply the positive orders. Exact matching-state transfer and
stopping certificates exclude width-five seeds attaining the dimension bound at the four
finite heights. The parameter arguments are proved from finite identities;
they are not extrapolated from a list of successful large examples.

The algebraic context overlaps signed-grid Hamilton theory. Yan's
Theorem~2.9~\cite{Yan} characterizes equal signs of Hamilton cycles when
one side is even and both sides exceed three. We give the face constraints
needed here directly, and do not claim separate historical priority for
the numerical span formula. The constructive restoration orders and their
interaction with stopping obstructions are the focus of this paper.

\section{Face coordinates and lower bounds for arbitrary seeds}\label{sec:lower}

The grid has
\[
 N=rc,\qquad M=2rc-r-c,\qquad F=(r-1)(c-1).
\]
Its $F$ bounded unit-face boundaries form a basis of the binary cycle
space. Indeed, a nonzero combination has an exposed edge in the outermost
nonzero face row, proving independence; the connected cycle-space
dimension is $M-N+1=F$. The face vector of a simple cycle is the indicator
of its enclosed unit squares, because their internal edges cancel.

\begin{lemma}[Four relations]\label{lem:fourrelations}
Suppose $r,c\ge3$ and $rc$ is even. Then
\[
 \dim \mathcal U(r,c)\le F-4,\qquad H(r,c)\ge rc+3.
\]
\end{lemma}
\begin{proof}
Every host vertex is on a Hamilton polygon, so none lies strictly inside
it. Let $A$ count the enclosed unit squares and let $I$ count the grid
edges internal to their union. Euler counting in the filled disk gives
$A-I=1$, while incidence counting gives $4A=N+2I$. Thus
\[
 A=N/2-1.
\]
Both edges at every grid corner belong to the cycle. Hence its four
corner-face coordinates $x_0,x_1,x_2,x_3$ are one. With
$\epsilon=(N/2-1)\bmod2$, every Hamilton face vector satisfies
\begin{equation}\label{eq:relations}
 x_1+x_0=x_2+x_0=x_3+x_0=0,
 \qquad \sum_f x_f+\epsilon x_0=0.
\end{equation}
The corner faces are distinct and a noncorner face exists. The first
three forms are independent on the corners; the last has a nonzero
noncorner coefficient. They are therefore four independent homogeneous
constraints on $\mathcal U(r,c)$.

Let $e_1,\ldots,e_t$ be any complete restoration order from a seed $S$,
with witnesses $C_1,\ldots,C_t$. Witness $C_i$ contains $e_i$ and no
$e_j$ with $j>i$. Their incidence matrix restricted to these ordered
targets is triangular with diagonal one. Consequently
\[
 M-|S|=t\le\dim \mathcal U(r,c)\le F-4,
 \qquad |S|\ge M-F+4=N+3.
\]
No hypothesis on the seed beyond being a spanning subgraph was used.
\end{proof}

\begin{corollary}[Basis from a sharp order]\label{cor:basis}
Under the hypotheses of Lemma~\ref{lem:fourrelations}, a complete order
from an $(N+3)$-edge seed has $F-4$ witnesses, and those very witnesses
form a basis of $\mathcal U(r,c)$. Such a seed is connected and initially
Hamilton-free.
\end{corollary}
\begin{proof}
The independent witnesses attain the dimension upper bound. The first
witness minus its target is a spanning path in the seed, proving
connectedness. If the seed contained a Hamilton cycle, its nonzero
vector would have zero restriction to every restoration target. This
is impossible: restriction to those targets is injective on the span
of the witness basis, by the same triangular matrix.
\end{proof}

For even-by-even grids, $\epsilon=1$. At width six and odd height,
$\epsilon=0$; at width five it varies with $R\bmod4$. The parity factor
in~\eqref{eq:relations} is retained whenever these domains are used.

\section{Ladders and an elementary width-four construction}\label{sec:four}

We use the edge notation
\[
 h(i,j)=\{(i,j),(i,j+1)\},\qquad
 v(i,j)=\{(i,j),(i+1,j)\}.
\]
An itinerary connects consecutive displayed vertices by the straight
grid path between them. A zero-length segment contributes no edge;
consecutive shared endpoints are written only once.

\begin{lemma}[Ladders]\label{lem:ladder}
For every integer $R\ge2$, $H(R,2)=3R-3$ and $\dim U(R,2)=1$.
\end{lemma}
\begin{proof}
A Hamilton cycle crosses each cut between successive rows a positive
even number of times. There are only two edges at each cut, so both
vertical rails are forced. Internal rungs cannot then occur, and the
two end rungs are forced. The perimeter is the unique Hamilton cycle.
Every internal rung must be seeded, since it lies in no Hamilton witness.
Before a first perimeter restoration, all but one of its $2R$ edges
must be present. This requires $(R-2)+(2R-1)=3R-3$ seed edges.
Seeding the full host except one end rung attains the bound in one step.
The seed is connected and Hamilton-free, including at $R=2$.
\end{proof}

For width four let $V_R$ be all $4(R-1)$ vertical edges and put
\begin{align*}
 S_R=V_R\cup\{&h(0,2),h(R-3,1),h(R-2,0),h(R-2,1),\\
              &h(R-2,2),h(R-1,0),h(R-1,2)\}.
\end{align*}
These seven horizontal edges are distinct for every $R\ge3$.
The full vertical rails are joined in row $R-2$, so $S_R$ is connected.
The corner $(0,0)$ has degree one. In particular $|S_R|=4R+3$ and it
contains no Hamilton cycle.

For $0\le i\le R-2$ define
\begin{align*}
 A_i=(V_R\setminus\{v(i,1),v(i,2)\})\cup\{&h(0,0),h(0,2),h(R-1,0),\\
 &h(R-1,2),h(i,1),h(i+1,1)\}.
\end{align*}
One itinerary for $A_i$ is
\begin{align*}
 (0,0)&\to(R-1,0)\to(R-1,1)\to(i+1,1)\to(i+1,2)\\
 &\to(R-1,2)\to(R-1,3)\to(0,3)\to(0,2)\\
 &\to(i,2)\to(i,1)\to(0,1)\to(0,0).
\end{align*}
Columns zero and three are traversed in full. Each middle column is
partitioned into $[0,i]$ and $[i+1,R-1]$. Thus this is one spanning
simple cycle, including at both endpoints of the index range.

For $1\le r\le R-3$ put
\begin{align*}
 D_r=\{&v(r-1,1),v(r-1,2),v(r,0),v(r,1),v(r+1,1),v(r+1,2)\},\\
 B_r=(V_R\setminus D_r)\cup\{&h(0,0),h(0,2),h(R-1,0),h(R-1,2),\\
 &h(r-1,1),h(r,0),h(r,1),h(r+1,0),h(r+1,1),h(r+2,1)\}.
\end{align*}
Its itinerary is
\begin{align*}
 (0,0)&\to(r,0)\to(r,1)\to(r,2)\to(r+1,2)\to(r+1,1)\\
 &\to(r+1,0)\to(R-1,0)\to(R-1,1)\to(r+2,1)\\
 &\to(r+2,2)\to(R-1,2)\to(R-1,3)\to(0,3)\to(0,2)\\
 &\to(r-1,2)\to(r-1,1)\to(0,1)\to(0,0).
\end{align*}
Column zero is partitioned at $r,r+1$, column three is traversed in
full, and each middle column is partitioned into
$[0,r-1],\{r\},\{r+1\},[r+2,R-1]$. These pieces prove spanning and
simplicity, including $r=1$, $r=R-3$ and their coincidence at $R=4$.
Write $B_r^{\rm right}$ for reflection in the vertical axis.

For orientation, consider $R=4$. The seed has 19 of the 24 host
edges. Its five missing edges, in restoration order, are
\[
 h(0,0),\ h(0,1),\ h(3,1),\ h(1,0),\ h(1,2).
\]
Their witnesses are $A_1,A_0,A_2,B_1,B_1^{\rm right}$, respectively.
The first step is pictured in Figure~\ref{fig:four-example}.
The descending sweeps in the general order do the same job: each
step makes a horizontal connection needed by the next cycle.
\begin{figure}[tbp]
\centering
\begin{minipage}{.45\linewidth}\centering
\setlength{\unitlength}{8mm}
\begin{picture}(4.5,4.5)
\put(0.75,3.75){\color{gray!25}\linethickness{0.3pt}\line(1,0){1}}%
\put(0.75,3.75){\color{gray!25}\linethickness{0.3pt}\line(0,-1){1}}%
\put(1.75,3.75){\color{gray!25}\linethickness{0.3pt}\line(1,0){1}}%
\put(1.75,3.75){\color{gray!25}\linethickness{0.3pt}\line(0,-1){1}}%
\put(2.75,3.75){\color{gray!25}\linethickness{0.3pt}\line(1,0){1}}%
\put(2.75,3.75){\color{gray!25}\linethickness{0.3pt}\line(0,-1){1}}%
\put(3.75,3.75){\color{gray!25}\linethickness{0.3pt}\line(0,-1){1}}%
\put(0.75,2.75){\color{gray!25}\linethickness{0.3pt}\line(1,0){1}}%
\put(0.75,2.75){\color{gray!25}\linethickness{0.3pt}\line(0,-1){1}}%
\put(1.75,2.75){\color{gray!25}\linethickness{0.3pt}\line(1,0){1}}%
\put(1.75,2.75){\color{gray!25}\linethickness{0.3pt}\line(0,-1){1}}%
\put(2.75,2.75){\color{gray!25}\linethickness{0.3pt}\line(1,0){1}}%
\put(2.75,2.75){\color{gray!25}\linethickness{0.3pt}\line(0,-1){1}}%
\put(3.75,2.75){\color{gray!25}\linethickness{0.3pt}\line(0,-1){1}}%
\put(0.75,1.75){\color{gray!25}\linethickness{0.3pt}\line(1,0){1}}%
\put(0.75,1.75){\color{gray!25}\linethickness{0.3pt}\line(0,-1){1}}%
\put(1.75,1.75){\color{gray!25}\linethickness{0.3pt}\line(1,0){1}}%
\put(1.75,1.75){\color{gray!25}\linethickness{0.3pt}\line(0,-1){1}}%
\put(2.75,1.75){\color{gray!25}\linethickness{0.3pt}\line(1,0){1}}%
\put(2.75,1.75){\color{gray!25}\linethickness{0.3pt}\line(0,-1){1}}%
\put(3.75,1.75){\color{gray!25}\linethickness{0.3pt}\line(0,-1){1}}%
\put(0.75,0.75){\color{gray!25}\linethickness{0.3pt}\line(1,0){1}}%
\put(1.75,0.75){\color{gray!25}\linethickness{0.3pt}\line(1,0){1}}%
\put(2.75,0.75){\color{gray!25}\linethickness{0.3pt}\line(1,0){1}}%
\put(0.75,3.75){\color{black}\linethickness{0.9pt}\line(0,-1){1}}%
\put(1.75,3.75){\color{black}\linethickness{0.9pt}\line(0,-1){1}}%
\put(2.75,3.75){\color{black}\linethickness{0.9pt}\line(1,0){1}}%
\put(2.75,3.75){\color{black}\linethickness{0.9pt}\line(0,-1){1}}%
\put(3.75,3.75){\color{black}\linethickness{0.9pt}\line(0,-1){1}}%
\put(0.75,2.75){\color{black}\linethickness{0.9pt}\line(0,-1){1}}%
\put(1.75,2.75){\color{black}\linethickness{0.9pt}\line(1,0){1}}%
\put(1.75,2.75){\color{black}\linethickness{0.9pt}\line(0,-1){1}}%
\put(2.75,2.75){\color{black}\linethickness{0.9pt}\line(0,-1){1}}%
\put(3.75,2.75){\color{black}\linethickness{0.9pt}\line(0,-1){1}}%
\put(0.75,1.75){\color{black}\linethickness{0.9pt}\line(1,0){1}}%
\put(0.75,1.75){\color{black}\linethickness{0.9pt}\line(0,-1){1}}%
\put(1.75,1.75){\color{black}\linethickness{0.9pt}\line(1,0){1}}%
\put(1.75,1.75){\color{black}\linethickness{0.9pt}\line(0,-1){1}}%
\put(2.75,1.75){\color{black}\linethickness{0.9pt}\line(1,0){1}}%
\put(2.75,1.75){\color{black}\linethickness{0.9pt}\line(0,-1){1}}%
\put(3.75,1.75){\color{black}\linethickness{0.9pt}\line(0,-1){1}}%
\put(0.75,0.75){\color{black}\linethickness{0.9pt}\line(1,0){1}}%
\put(2.75,0.75){\color{black}\linethickness{0.9pt}\line(1,0){1}}%
\put(0.75,3.75){\circle*{.11}}%
\put(1.75,3.75){\circle*{.11}}%
\put(2.75,3.75){\circle*{.11}}%
\put(3.75,3.75){\circle*{.11}}%
\put(0.75,2.75){\circle*{.11}}%
\put(1.75,2.75){\circle*{.11}}%
\put(2.75,2.75){\circle*{.11}}%
\put(3.75,2.75){\circle*{.11}}%
\put(0.75,1.75){\circle*{.11}}%
\put(1.75,1.75){\circle*{.11}}%
\put(2.75,1.75){\circle*{.11}}%
\put(3.75,1.75){\circle*{.11}}%
\put(0.75,0.75){\circle*{.11}}%
\put(1.75,0.75){\circle*{.11}}%
\put(2.75,0.75){\circle*{.11}}%
\put(3.75,0.75){\circle*{.11}}%
\put(.15,3.65){\makebox(0,0){\scriptsize 0}}%
\put(0.75,4.15){\makebox(0,0){\scriptsize 0}}%
\put(.15,2.65){\makebox(0,0){\scriptsize 1}}%
\put(1.75,4.15){\makebox(0,0){\scriptsize 1}}%
\put(.15,1.65){\makebox(0,0){\scriptsize 2}}%
\put(2.75,4.15){\makebox(0,0){\scriptsize 2}}%
\put(.15,0.6499999999999999){\makebox(0,0){\scriptsize 3}}%
\put(3.75,4.15){\makebox(0,0){\scriptsize 3}}%
\end{picture}\\The seed $S_4$
\end{minipage}\hfill
\begin{minipage}{.45\linewidth}\centering
\setlength{\unitlength}{8mm}
\begin{picture}(4.5,4.5)
\put(0.75,3.75){\color{gray!25}\linethickness{0.3pt}\line(1,0){1}}%
\put(0.75,3.75){\color{gray!25}\linethickness{0.3pt}\line(0,-1){1}}%
\put(1.75,3.75){\color{gray!25}\linethickness{0.3pt}\line(1,0){1}}%
\put(1.75,3.75){\color{gray!25}\linethickness{0.3pt}\line(0,-1){1}}%
\put(2.75,3.75){\color{gray!25}\linethickness{0.3pt}\line(1,0){1}}%
\put(2.75,3.75){\color{gray!25}\linethickness{0.3pt}\line(0,-1){1}}%
\put(3.75,3.75){\color{gray!25}\linethickness{0.3pt}\line(0,-1){1}}%
\put(0.75,2.75){\color{gray!25}\linethickness{0.3pt}\line(1,0){1}}%
\put(0.75,2.75){\color{gray!25}\linethickness{0.3pt}\line(0,-1){1}}%
\put(1.75,2.75){\color{gray!25}\linethickness{0.3pt}\line(1,0){1}}%
\put(1.75,2.75){\color{gray!25}\linethickness{0.3pt}\line(0,-1){1}}%
\put(2.75,2.75){\color{gray!25}\linethickness{0.3pt}\line(1,0){1}}%
\put(2.75,2.75){\color{gray!25}\linethickness{0.3pt}\line(0,-1){1}}%
\put(3.75,2.75){\color{gray!25}\linethickness{0.3pt}\line(0,-1){1}}%
\put(0.75,1.75){\color{gray!25}\linethickness{0.3pt}\line(1,0){1}}%
\put(0.75,1.75){\color{gray!25}\linethickness{0.3pt}\line(0,-1){1}}%
\put(1.75,1.75){\color{gray!25}\linethickness{0.3pt}\line(1,0){1}}%
\put(1.75,1.75){\color{gray!25}\linethickness{0.3pt}\line(0,-1){1}}%
\put(2.75,1.75){\color{gray!25}\linethickness{0.3pt}\line(1,0){1}}%
\put(2.75,1.75){\color{gray!25}\linethickness{0.3pt}\line(0,-1){1}}%
\put(3.75,1.75){\color{gray!25}\linethickness{0.3pt}\line(0,-1){1}}%
\put(0.75,0.75){\color{gray!25}\linethickness{0.3pt}\line(1,0){1}}%
\put(1.75,0.75){\color{gray!25}\linethickness{0.3pt}\line(1,0){1}}%
\put(2.75,0.75){\color{gray!25}\linethickness{0.3pt}\line(1,0){1}}%
\put(0.75,3.75){\color{black}\linethickness{0.9pt}\line(0,-1){1}}%
\put(1.75,3.75){\color{black}\linethickness{0.9pt}\line(0,-1){1}}%
\put(2.75,3.75){\color{black}\linethickness{0.9pt}\line(1,0){1}}%
\put(2.75,3.75){\color{black}\linethickness{0.9pt}\line(0,-1){1}}%
\put(3.75,3.75){\color{black}\linethickness{0.9pt}\line(0,-1){1}}%
\put(0.75,2.75){\color{black}\linethickness{0.9pt}\line(0,-1){1}}%
\put(1.75,2.75){\color{black}\linethickness{0.9pt}\line(1,0){1}}%
\put(3.75,2.75){\color{black}\linethickness{0.9pt}\line(0,-1){1}}%
\put(0.75,1.75){\color{black}\linethickness{0.9pt}\line(0,-1){1}}%
\put(1.75,1.75){\color{black}\linethickness{0.9pt}\line(1,0){1}}%
\put(1.75,1.75){\color{black}\linethickness{0.9pt}\line(0,-1){1}}%
\put(2.75,1.75){\color{black}\linethickness{0.9pt}\line(0,-1){1}}%
\put(3.75,1.75){\color{black}\linethickness{0.9pt}\line(0,-1){1}}%
\put(0.75,0.75){\color{black}\linethickness{0.9pt}\line(1,0){1}}%
\put(2.75,0.75){\color{black}\linethickness{0.9pt}\line(1,0){1}}%
\put(0.75,3.75){\color{red!75!black}\linethickness{1.8pt}\line(1,0){1}}%
\put(0.75,3.75){\circle*{.11}}%
\put(1.75,3.75){\circle*{.11}}%
\put(2.75,3.75){\circle*{.11}}%
\put(3.75,3.75){\circle*{.11}}%
\put(0.75,2.75){\circle*{.11}}%
\put(1.75,2.75){\circle*{.11}}%
\put(2.75,2.75){\circle*{.11}}%
\put(3.75,2.75){\circle*{.11}}%
\put(0.75,1.75){\circle*{.11}}%
\put(1.75,1.75){\circle*{.11}}%
\put(2.75,1.75){\circle*{.11}}%
\put(3.75,1.75){\circle*{.11}}%
\put(0.75,0.75){\circle*{.11}}%
\put(1.75,0.75){\circle*{.11}}%
\put(2.75,0.75){\circle*{.11}}%
\put(3.75,0.75){\circle*{.11}}%
\put(.15,3.65){\makebox(0,0){\scriptsize 0}}%
\put(0.75,4.15){\makebox(0,0){\scriptsize 0}}%
\put(.15,2.65){\makebox(0,0){\scriptsize 1}}%
\put(1.75,4.15){\makebox(0,0){\scriptsize 1}}%
\put(.15,1.65){\makebox(0,0){\scriptsize 2}}%
\put(2.75,4.15){\makebox(0,0){\scriptsize 2}}%
\put(.15,0.6499999999999999){\makebox(0,0){\scriptsize 3}}%
\put(3.75,4.15){\makebox(0,0){\scriptsize 3}}%
\end{picture}\\The first Hamilton witness $A_1$
\end{minipage}
\caption{The width-four construction at $R=4$. Row and column labels
start at zero. On the left, black edges are seeded and pale edges are absent from
the seed. On the right, the black and thick edges form a witness
through all $16$ vertices; pale edges are omitted from that witness. Its red (thick)
top-left edge $h(0,0)$ is the only edge not in the seed.}
\label{fig:four-example}
\end{figure}

The complete order is
\begin{center}\small
\begin{tabular}{lll}
\toprule
Targets & Witnesses & Number\\\midrule
$h(0,0)$ & $A_{R-3}$ & $1$\\
$h(i,1)$, $i=R-4,\ldots,0$ & $A_i$ & $R-3$\\
$h(R-1,1)$ & $A_{R-2}$ & $1$\\
$h(r,0),h(r,2)$, $r=R-3,\ldots,1$ & $B_r,B_r^{\rm right}$ & $2(R-3)$\\
\bottomrule
\end{tabular}
\end{center}
The first cycle has only its stated target missing. In the middle sweep,
$h(i+1,1)$ is seeded or is the preceding restoration. The middle column
is then complete. In the outer sweep, $h(r+1,0)$ and $h(r+1,2)$ are
seeded or already restored, and all other non-target edges of the
corresponding cycles are present. Each target is absent beforehand.
The displayed ranges partition all missing horizontal edges; all vertical
edges were seeded. At $R=3$ both sweeps are empty and the two remaining
steps still apply. Hence the final graph is the whole host and there are
$1+(R-3)+1+2(R-3)=3R-7$ restorations. Lemma~\ref{lem:fourrelations}
and Corollary~\ref{cor:basis} prove the width-four part of
Theorem~\ref{thm:narrow}.

\section{Finite templates and uniform strip constructions}\label{sec:templates}

The remaining positive constructions use a common substitution principle.
Its purpose is to enlarge a known restoration order without searching for
new cycles at every size. A cycle crossing the insertion cut breaks into
paths in the old graph. Inside the inserted strip we join the same
boundary endpoints, using every new vertex exactly once. The old and new
paths then form a single spanning cycle.

Three conditions must be kept separate. The replacement must preserve
one cycle, its edges must already be available at that step, and the
step's target must remain the only missing edge of the cycle. A path
cover addresses the first condition; the edge-state identities below
address the second and third throughout a repeated sequence.
We state the geometric and chronological parts separately.

\begin{lemma}[Identity path substitution]\label{lem:path}
Cut a Hamilton cycle across a horizontal or vertical grid cut. Suppose
an inserted strip has a vertex-spanning, vertex-disjoint path cover,
with exactly one path replacing each crossed edge and with the same
endpoint pairing. Replacing the crossed edges by these paths gives one
Hamilton cycle. Repeated identical strips may be concatenated, including
zero copies. For a restoration witness, legality is preserved if the
target does not cross the cut and every new path and attachment edge
is already present in the current graph.
\end{lemma}
\begin{proof}
Each old crossed edge is replaced by one path with the same endpoints.
The replacement interiors are disjoint and contain all new vertices.
Expanding a single cyclic traversal of the old cycle therefore gives
one cyclic traversal through every old and new vertex exactly once.
Repeated copies join at the same terminals, proving the repeated and
zero-copy assertions. Under the availability hypotheses all edges of
the new cycle except the translated target are already present; the
target remains absent and belongs to the cycle.
\end{proof}

We next encode the \emph{current graph}, not a selected cycle.
For a width-$w$ graph define
\[
 \HH_i=\sum_{j=0}^{w-2}2^j\boldsymbol1_{\{h(i,j)\text{ present}\}},
 \qquad
 \VV_i=\sum_{j=0}^{w-1}2^j\boldsymbol1_{\{v(i,j)\text{ present}\}}.
\]
The last vertical mask is zero, since no edge leaves the bottom row.
The sequence of row pairs $(\HH_i,\VV_i)$ therefore determines every
edge of the graph. We call this sequence a \emph{row word}; juxtaposition
means concatenation and $X^k$ means $k$ consecutive copies of a row block.
Word equality is simply equality of the encoded graphs.

We distinguish objects that the source files name with the same letters:
$\mathcal U(r,c)$ is a vector space, $\mathbf G,\mathbf H$ are finite
orders, and $\mathsf Z,\mathsf U,\mathsf D,\mathsf F$ are two-row graph
words. Record boundaries are $t_A,t_C,t_D,t_E,t_J$. In Section~\ref{sec:upperfive}
the marked grammar blocks are $\mathcal P,\mathcal X,\mathcal Q,\mathcal Y,\mathcal Z$;
they are local to that section. Section~\ref{sec:capfive} uses $\Gamma_R$
for a graph, $C_R^{(0)},C_R^{(2)}$ for its distinguished cycles, and
lowercase $\mathsf p,\mathsf x,\mathsf z$ for cost words. The stopping
sets $T^A_r,T^B_r$ of Section~\ref{sec:interior} are different from the
width-four cycles $A_i,B_r$. The support's notation correspondence
table records the older data-file aliases; no scientific input is renamed.

Hexadecimal numbers are used only to keep the masks short. For example,
at width five, $(\htm e,\htm{1d})=(14,29)$ has horizontal edges in
columns $1,2,3$ and downward edges in columns $0,2,3,4$.
Adding $h(i,0)$ changes the first mask from $\htm e$ to $\htm f$.
This convention applies to every mask table below.

\begin{lemma}[Moving a repeated word]\label{lem:word}
Suppose a legal finite block changes a core word $P$ into $Q$, leaving
its whole exterior unchanged. If $QY=XP$, the corresponding legal
lift, when available, changes
\[
 X^aPY^b\longrightarrow X^aQY^b=X^{a+1}PY^{b-1}
 \quad(a\ge0,\ b\ge1).
\]
The identity $XQ=PY$ gives the reverse sweep. After the last repeat, the
original block supplies the final $P\to Q$ step. All statements include
zero-copy endpoints on the exhausted side.
\end{lemma}
\begin{proof}
In the reverse sweep, $X$ is the unprocessed side and $Y$ the processed side.
The equality uses only concatenation of row sequences. Induct on the number
of processed copies. Legality of each individual block is supplied
by Lemma~\ref{lem:path} and the exact available graph words, rather
than by the word equality alone. The final application has the
exhausted exponent zero and produces the enlarged post-source state.
\end{proof}

For example, take two unprocessed copies. The identity $QY=XP$ gives
\[
 PY^2\longrightarrow QY^2=XPY
 \longrightarrow XQY=X^2P
 \longrightarrow X^2Q.
\]
Each arrow is the same finite block, applied at its current position.
An already processed block is $X$, an unprocessed block is $Y$, and
the changing part is $P$. This is the induction behind a sweep through
an arbitrarily long strip. The final arrow uses the original block
after no $Y$ remains; it is not another insertion.

\subsection{The fixed even widths eight through sixteen}

For $w\in\{8,10,12,14,16\}$ we start from two fixed finite restoration
orders. A \emph{source} means such an explicit order, including its seed,
targets and witnessing cycles. A complete source $\mathbf{G}$ has height 26 and
an auxiliary source $\mathbf{H}$ has height 28. Let $\mathbf{G}_i$ denote the graph after
$i$ source additions. All record intervals below are half open. The
finite data specify $\mathbf{G}$, the required prefix of $\mathbf{H}$, every target and
witness, and their path covers. The notation $\mathbf{G}[p,q)$ means source
records $p,\ldots,q-1$; the corresponding graph changes from $\mathbf{G}_p$ to
$\mathbf{G}_q$. The auxiliary order supplies a local two-row move that the
shorter order cannot supply by itself.

Put $L_w=2^w-1$, $K_w=2^{w-1}-1$ and
\[
 z=2^{w-3}-8,\quad \alpha=7+7\cdot2^{w-3},\quad
 \beta=15+3\cdot2^{w-2}.
\]
The available two-row words are
\begin{align*}
 \mathsf{Z}&=((z,\alpha),(z,\beta)),&
 \mathsf{U}&=((z+2,\alpha),(z+2,\beta)),\\
 \mathsf{D}&=((K_w-1,L_w),(K_w-1,L_w)),&
 \mathsf{F}&=((K_w,L_w),(K_w,L_w)).
\end{align*}
The letters name four successive states of an inserted pair of rows:
$\mathsf{Z}$ is its initial sparse state, $\mathsf{U}$ adds one horizontal edge in each
row, $\mathsf{D}$ has all edges except each row's leftmost horizontal edge,
and $\mathsf{F}$ has all edges. Thus the construction first activates a pair,
then fills its interior, and finally closes its left boundary.

Here is the path replacement inside $\mathsf{Z}$ at width eight. Its top and
bottom attachment columns are $0,1,2,3,6,7$. Five paths go straight
through the two new rows at columns $0,1,2,6,7$. The sixth enters at
top column $3$, follows that row through columns $4$ and $5$, goes down at
column $5$, and returns along the bottom row to column $3$. These six
disjoint paths cover all $16$ new vertices and reconnect each attachment
column to itself. At general width $w$, the sixth path turns at
column $w-3$ instead. This explains the identity-path condition in
ordinary graph terms; the other required routes have the same
explicit path interpretation in the supplied mathematical notes.

The required
top attachment for $\mathsf{Z},\mathsf{U}$ is $\beta$ and for $\mathsf{D},\mathsf{F}$ it is $L_w$.
Write $E_T(B,t,k)$ for inserting $k$ copies of $T$ after source row $t$.
For a graph insertion the old outgoing mask at row $t$ must
\emph{equal} the required attachment mask. For a cycle lift, its
crossing columns must equal the selected route's port set; these may
be a subset of the graph's available attachment columns. The route's
internal edges need only be \emph{contained} in the available tile.
These are three different tests.
In a two-cut operation the lower actual cut is shifted by the number
of rows inserted above it.

\begin{lemma}[Finite strip verification]\label{lem:banks}
For each width in Table~\ref{tab:boundaries}, the supplied explicit
sources and routes satisfy the following finite conditions.
Each source witness is one Hamilton cycle at its specified graph state
with exactly its target missing. At every use in Table~\ref{tab:stages},
the target does not cross the insertion cut and the route is a spanning identity path
cover contained in its available row word. The whole-state bridges are
\begin{equation}\label{eq:bridges}
 \mathbf{H}_0=E_{\mathsf{Z}}(\mathbf{G}_0,21,1),\quad \mathbf{H}_{t_A}=E_{\mathsf{Z}}(\mathbf{G}_{t_A},21,1),\quad
 \mathbf{H}_{{t_A}+2}=E_{\mathsf{U}}(\mathbf{G}_{t_A},19,1).
\end{equation}
The activation, interior and left-seam core changes satisfy
$Q\mathsf{Z}=\mathsf{U}P$, $Q\mathsf{U}=\mathsf{D}P$ and $\mathsf{D}Q=P\mathsf{F}$, respectively. The two relocations are
\[
 E_{\mathsf{U}}(\mathbf{G}_{{t_A}+2},19,k)=E_{\mathsf{U}}(\mathbf{G}_{{t_A}+2},21,k),\quad
 E_{\mathsf{D}}(\mathbf{G}_{t_E},15,k)=E_{\mathsf{D}}(\mathbf{G}_{t_E},17,k).
\]
\end{lemma}
\begin{proof}[Finite verification and its mathematical interpretation]
These conditions are finite assertions about explicitly listed edges, paths and
source indices. The exact inputs and separately implemented checking
routes are specified by width in the support's finite-input index and
proof notes. A cycle check verifies unit edges, distinct vertices,
connectivity, the target and its actual chronological graph state.
A route check expands each prescribed terminal path, verifies that
all tile vertices occur exactly once, and excludes extra components.
The remaining equalities are reconstructed from whole edge-state words.

There is also a short uniform description of the three core identities.
With $d=(K_w-1,L_w)$, $f=(K_w,L_w)$ and
$p=(2^{w-2}-6,\beta)$, their before/after cores are
\[
 \mathsf{U}\mathsf{Z}\to \mathsf{U}\mathsf{U},\qquad dp\mathsf{U}\to dddp,\qquad dddf\to dfff.
\]
Substitution gives $Q\mathsf{Z}=\mathsf{U}P$, $Q\mathsf{U}=\mathsf{D}P$ and $\mathsf{D}Q=P\mathsf{F}$ directly.
The finite check establishes that the source graphs listed in the finite data have these
cores and exactly the unchanged exteriors asserted. For relocation,
the intervening existing pair is exactly $\mathsf{U}$ or $\mathsf{D}$, with the same
attachments, so copies move past an identical word for every $k$.
No universal construction is assumed as a finite premise.
\end{proof}

\paragraph{A literal activation step at width eight.}
Take the auxiliary source $\mathbf H$ at record $53=t_A$. Its next
target is $h(22,1)$, followed by $h(23,1)$. Rows $20,21,22,23$ have
horizontal masks $\htm{1a},\htm{1a},\htm{18},\htm{18}$ before these
two records and $\htm{1a}$ throughout afterward; their vertical masks
stay $\htm{e7},\htm{cf},\htm{e7},\htm{cf}$. Thus precisely the core
$\mathsf U\mathsf Z$ becomes $\mathsf U\mathsf U$, while every edge
outside these four rows stays fixed. In the first step only row $22$'s
horizontal bit $1$ changes.

Here is the \emph{entire first witnessing cycle}, encoded by its row
masks. Each pair lists its horizontal and outgoing vertical edges, so
the table alone reconstructs every cycle edge.
\begin{center}\small
\begin{tabular}{rc rc rc rc}\toprule
Row&$\HH/\VV$&Row&$\HH/\VV$&Row&$\HH/\VV$&Row&$\HH/\VV$\\\midrule
0&\htm{7b}/\htm{8d}&7&\htm{30}/\htm{cf}&14&\htm{18}/\htm{e7}&21&\htm{1a}/\htm{c9}\\
1&\htm{32}/\htm{db}&8&\htm{18}/\htm{e7}&15&\htm{18}/\htm{cf}&22&\htm{1a}/\htm{e7}\\
2&\htm{12}/\htm{ed}&9&\htm{18}/\htm{cf}&16&\htm{18}/\htm{e7}&23&\htm{18}/\htm{cf}\\
3&\htm{12}/\htm{db}&10&\htm{18}/\htm{e7}&17&\htm{18}/\htm{cf}&24&\htm{18}/\htm{e7}\\
4&\htm{14}/\htm{e7}&11&\htm{18}/\htm{cf}&18&\htm{18}/\htm{e7}&25&\htm{0d}/\htm{f0}\\
5&\htm{18}/\htm{cf}&12&\htm{18}/\htm{e7}&19&\htm{18}/\htm{cf}&26&\htm{0f}/\htm{e1}\\
6&\htm{30}/\htm{9f}&13&\htm{18}/\htm{cf}&20&\htm{18}/\htm{e7}&27&\htm{5f}/\htm{00}\\
\bottomrule\end{tabular}
\end{center}
The edges have degree two at every vertex and form one connected cycle.
Comparing with the current source state gives precisely the missing edge
$h(22,1)$. Both cuts $19$ and $23$ have available attachment mask
$\htm{cf}$, and this witness crosses each at columns $0,1,2,3,6,7$.
At either cut its six edges may be replaced by the six identity paths
described above. At cut $19$ those paths lie in $\mathsf U$ (they use
only $\mathsf Z$'s edges); at cut $23$ they lie in $\mathsf Z$.
The target crosses neither cut and is translated with its source row.
The lifted cycle therefore has that target as its only missing edge.
Repeating the routes inserts any number of row pairs without changing
the exterior pairing. The second source record completes the core move;
the finite route test applies to its own witness in the same way.
This is the local move repeated in Stage 2, not a new source order.

\begin{table}[tb]
\centering
\caption{Source boundaries for the fixed-width constructions. $\mathbf{G}$ has ${t_J}$
records; only $\mathbf{H}$'s two records $[{t_A},{t_A}+2)$ are nonredundant.}\label{tab:boundaries}
\begin{tabular}{rrrrrrr}\toprule
$w$&${t_A}$&${t_C}$&${t_D}$&${t_E}$&${t_J}$&${t_D}-{t_C}$\\\midrule
8&53&115&125&151&171&10\\
10&67&153&167&201&221&14\\
12&81&191&209&251&271&18\\
14&95&229&251&301&321&22\\
16&109&267&293&351&371&26\\\bottomrule
\end{tabular}
\end{table}

\begin{table}[tb]
\centering\small
\caption{Uniform eight-stage height order at $R=26+2k$.
Two-cut positions are source positions; $a$ indexes processed copies.}
\label{tab:stages}
\begin{tabular}{cll}\toprule
Stage&Source interval&Inserted words and iteration\\\midrule
1&$\mathbf{G}[0,{t_A})$&$\mathsf{Z}$ at 21, $k$ copies\\
2&$\mathbf{H}[{t_A},{t_A}+2)$&$\mathsf{U}$ at 19, $a$; $\mathsf{Z}$ at 23, $k-1-a$; $a=0,\ldots,k-1$\\
3&$\mathbf{G}[{t_A},{t_A}+2)$&$\mathsf{U}$ at 19, $k$\\
4&$\mathbf{G}[{t_A}+2,{t_C})$&$\mathsf{U}$ at 21, $k$\\
5&$\mathbf{G}[{t_C},{t_D})$&$\mathsf{D}$ at 17, $a$; $\mathsf{U}$ at 21, $k-a$; $a=0,\ldots,k$\\
6&$\mathbf{G}[{t_D},{t_E})$&$\mathsf{D}$ at 17, $k$\\
7&$\mathbf{G}[{t_E},{t_E}+2)$&$\mathsf{D}$ at 15, $a$; $\mathsf{F}$ at 19, $k-a$; $a=k,\ldots,0$\\
8&$\mathbf{G}[{t_E}+2,{t_J})$&$\mathsf{F}$ at 19, $k$\\\bottomrule
\end{tabular}
\end{table}

Start with $E_{\mathsf{Z}}(\mathbf{G}_0,21,k)$. Stage 1 ends at
$E_{\mathsf{Z}}(\mathbf{G}_{t_A},21,k)$. For $k>0$, the bridges~\eqref{eq:bridges} initialize
Stage 2; $Q\mathsf{Z}=\mathsf{U}P$ processes its inserted pairs. Its endpoint is
$E_{\mathsf{U}}(\mathbf{G}_{t_A},19,k)$. At $k=0$ Stage 2 is empty and this is simply $\mathbf{G}_{t_A}$;
no larger source is inserted into a smaller host. Stage 3 and the
$\mathsf{U}$ relocation give $E_{\mathsf{U}}(\mathbf{G}_{{t_A}+2},21,k)$. Stage 4 reaches
$E_{\mathsf{U}}(\mathbf{G}_{t_C},21,k)$. Lemma~\ref{lem:word} with $Q\mathsf{U}=\mathsf{D}P$ makes Stage 5 end
at $E_{\mathsf{D}}(\mathbf{G}_{{t_D}},17,k)$. Stage 6 and the $\mathsf{D}$ relocation give
$E_{\mathsf{D}}(\mathbf{G}_{t_E},15,k)$. The reverse identity $\mathsf{D}Q=P\mathsf{F}$ proves the descending
Stage 7 and gives $E_{\mathsf{F}}(\mathbf{G}_{{t_E}+2},19,k)$. Stage 8 ends at
$E_{\mathsf{F}}(\mathbf{G}_{t_J},19,k)$, the full host. Every intermediate block is legal by
the finite conditions and Lemma~\ref{lem:path}.

The 26-row seed has $26w+3$ edges. Each inserted pair contributes
$2w$ seed edges, so the enlarged seed has $Rw+3$ edges. The stage
counts give
\[
 {t_J}+\bigl(({t_D}-{t_C})+4\bigr)k
 =25(w-1)-4+(2w-2)k=(R-1)(w-1)-4.
\]
The seed contains a spanning path, and the untouched top-left corner
has degree one. This proves the optimal fixed-width constructions.

\subsection{The large even two-parameter family}\label{subsec:large}

The second parameter introduces a genuine interaction: a path routed
through new rows may also have to traverse new columns. It is not
enough to check row insertion and column insertion separately.
We widen the finite source orders first, and then verify how every
height route passes through the widened region.

For $n=18+2m$ the same height argument is applied after widening
two explicitly specified sources of widths 18 and heights 26,28. The complete
26-row source has 421 records; the auxiliary source has a 126-record
prefix whose first 124 records are exact lifts of the first source.
The width schedule has 24 repeated blocks of total source length 50.
It begins by inserting empty-vertical column pairs at cut 3 and ends
with a full inserted-column mask. The detailed fixed schedule is in
\htm{proof\_notes/even18.md}.

At a row/column crossing, let $a$ indicate use of the row tile's
horizontal cut edges and let $b$ indicate use of the column tile's
vertical cut edges. Every required crossing satisfies $a+b=1$.
If $(a,b)=(1,0)$, extend the horizontal paths through the new columns.
If $(a,b)=(0,1)$, add one vertical identity path in each new column.
Both operations preserve all old endpoint pairings and cover every
new vertex. The second case adds height ports and is not treated as
if the original port set were unchanged.

At each height-stage boundary, column copies relocate to cut 3.
To record this interaction, attach one additional bit $\gamma$ to
each source row $(\HH,\VV)$: it says whether that row has the
vertical edge in each repeated new column. This is the only meaning
of a \emph{decorated row}. Its interpretation at width $18+2m$ is
\begin{align*}
 \HH'&=(\HH\mathbin{\&}7)
 +(2^{2m+1}-1)2^3+\lfloor\HH/16\rfloor2^{4+2m},\\
 \VV'&=(\VV\mathbin{\&}15)
 +\gamma(2^{2m}-1)2^4+\lfloor\VV/16\rfloor2^{4+2m}.
\end{align*}
Here $\&$ retains the indicated low-order binary digits. The formulas
leave columns before the cut in place, insert the repeated columns,
and shift the old columns after the cut. The cut bit of $\HH$ is
one at these states. This rowwise interpretation preserves
concatenation. The three core identities, three bridges and two
relocations therefore remain exact after any number of inserted
column pairs. In particular width moves remain exact after height
strips are inserted: the decorated strip rows have the same
specified bits at every traversed column. Availability is checked
alongside the path-cover crossing condition.

The boundaries in Table~\ref{tab:stages} become
\begin{align*}
 {t_A}&=124+14m,& {t_C}&=305+38m,&{t_D}&=335+42m,\\
 {t_E}&=403+50m,&{t_J}&=421+50m.
\end{align*}
The finite verification checks 423 nonredundant source witnesses, all
required column and row routes, 511 crossings, and the decorated
identities. Lemmas~\ref{lem:path}--\ref{lem:word} and the rowwise
interpretation then give the whole order for every $k,m\ge0$.
Its seed size and restoration count are
\begin{align*}
 471+36k+52m+4km&=(26+2k)(18+2m)+3,\\
 421+34k+50m+4km&=(25+2k)(17+2m)-4.
\end{align*}
The explicit final graph is full; edge counts alone are not used to
infer completeness. This proves the large-family construction.

\subsection{Width six}

Width six uses single-row straight-rail substitution, allowing odd
heights as well. At $R\ge10$ its seed has the following row masks:
\begin{center}\small
\begin{tabular}{ccc}\toprule
Row&$\HH$&$\VV$\\\midrule
0&\htm{17}&\htm{38}\\1&\htm{03}&\htm{3c}\\
2&\htm{01}&\htm{3f}\\3&\htm{04}&\htm{3f}\\
$4,\ldots,R-5$&\htm{00}&\htm{3f}\\
$R-4$&\htm{08}&\htm{27}\\$R-3$&\htm{1e}&\htm{0f}\\
$R-2$&\htm{1a}&\htm{23}\\$R-1$&\htm{1f}&\htm{00}\\\bottomrule
\end{tabular}
\end{center}
There are $6R+3$ edges. The first witness minus its target is a
spanning path, and the seed has a degree-one corner. The order has
eight phases, printed with all 41 source schemas in
\htm{proof\_notes/width6.md}. The sources are the 41 witnesses of
one fixed $10\times6$ certificate, supplied directly as
\nolinkurl{finite_inputs/OLD_10X6.json} in the support.
Every designated insertion cut
uses all six rails; replacing each cut edge by a straight path
therefore covers every new vertex.

For each event the schema writes $R=10+a+b$ and gives its source
index, insertion cuts and affine target coordinate. The actual
before/after edge state is reconstructed from the seed and ordered
event phases. Every primitive edge availability comparison is an
integral affine sign condition. In each such condition the active
variable coefficients have one sign. If $L=c_0+pa+qb$ and $pq\ge0$,
clamping each variable to $\min(a,K_{\mathrm{cl}})$ or $\min(b,K_{\mathrm{cl}})$ preserves its
sign whenever $K_{\mathrm{cl}}>|c_0|$: an active clamped variable dominates the
constant with the same sign before and after clamping. Here the 83 distinct comparison atoms have maximum absolute constant
$9$ and no opposite-sign active coefficients. Thus $K_{\mathrm{cl}}=10$ suffices (the retained data call this $K=10$):
the 121 pairs $(a,b)\in\{0,\ldots,10\}^2$ cover every sign case,
including the unbounded regions mapped to a boundary cell. All 6,772
Boolean obligations hold on these cells, giving 819,412 exact evaluations.
Clamping preserves each atom and hence each Boolean combination; it
therefore proves every obligation on the entire nonnegative domain. Entire new
rail intervals are initially present, not sampled edge by edge.
The source/phase partition and these availability checks prove every
event legal. More precisely, the chronological position of an event
is a bijection onto $0,\ldots,5R-10$. Before that position, the
available graph consists exactly of the seed and the preceding targets;
the lifted spanning cycle contains the current target and otherwise
uses that graph. Every host edge outside the seed is the target of
exactly one event. This proves completeness as an equality of edge
sets, as well as giving the count $5R-9$. The four complete certificates at heights $6,7,8,9$ supply the
remaining endpoints. This proves the width-six part of
Theorem~\ref{thm:narrow}.

\section{Completing the even-grid classification}\label{sec:dispatcher}

The remaining finite endpoint orders are collected in the following
disjoint selection. Each certificate is an explicitly listed seed, an ordered
target list and one Hamilton witness per target.
\begin{center}\small
\begin{tabular}{llr}\toprule
Smaller dimension&Larger dimensions used&Number\\\midrule
8&$8,10,\ldots,24$&9\\
10&$10,12,\ldots,24$&8\\
12&$12,14,\ldots,24$&7\\
14&$14,16,\ldots,24$&6\\
Both in $\{16,18,20,22,24\}$&All unordered pairs with repetition&15\\\bottomrule
\end{tabular}
\end{center}
These are 45 distinct even boundary pairs. Together with the four
width-six endpoints they give 49 explicit boundary certificates,
including the odd-height corollary's two extra endpoints. Their
geometric verification checks the entire final host, the actual
chronology and one connected spanning cycle at every step. The
inputs and checks are indexed in the support; they are finite
premises, not an assumed all-height theorem.

\begin{proof}[Proof of Theorem~\ref{thm:even}]
Transpose if necessary and write $a\le b$ for the even dimensions.
If $a=2$, use Lemma~\ref{lem:ladder}. If $a=4$, use
Section~\ref{sec:four}; if $a=6$, use Theorem~\ref{thm:narrow}.
For $a\in\{8,10,12,14,16\}$ and $b\ge26$, use the corresponding
fixed-width construction. If $a\ge18$ and $b\ge26$, use the large
family of Section~\ref{subsec:large} with $R=b,n=a$. Every remaining
pair is one of the 45 displayed finite pairs.

These cases exhaust the domain and supply a complete $(ab+3)$-edge
construction whenever $a\ge4$. Transposition is a graph isomorphism:
it preserves the entire seed, target order, sole-missing-edge property
and witness span. Lemma~\ref{lem:fourrelations} gives the ordinary
minimum and Corollary~\ref{cor:basis} gives the full-span basis. The
stated seed properties are retained in each branch.

Finally $H(2,8)=21\ne19=2\cdot8+3$ excludes the even cutoff two.
The classification proves sufficiency of the even cutoff four.
\end{proof}

\Needspace{15\baselineskip}
\section{A uniform width-five upper order}\label{sec:upperfive}

For even $R\ge8$ use the following seed, with hexadecimal masks:
\begin{center}\small
\begin{tabular}{ccc}\toprule
Row&$\HH$&$\VV$\\\midrule
0&\htm{e}&\htm{1d}\\1&\htm{f}&\htm{1e}\\2&\htm{1}&\htm{1d}\\
$3\le r\le R-3$, odd $r$&\htm{2}&\htm{1b}\\
$3\le r\le R-3$, even $r$&\htm{2}&\htm{1d}\\
$R-2$&\htm{6}&\htm{13}\\$R-1$&\htm{f}&\htm{0}\\\bottomrule
\end{tabular}
\end{center}
Its size is $7+8+5+5(R-5)+5+4=5R+4$. The order is:
\begin{enumerate}[label=\Roman*.,leftmargin=*]
\item $h(0,0),h(2,1)$.
\item $h(r,3)$ for $r=2,3,\ldots,R-2$.
\item $v(R-2,2),v(R-2,3)$.
\item $v(1,0),h(2,2),h(3,2),v(0,1),v(2,1),h(3,0)$.
\item For $r=4,6,\ldots,R-6$, in that order,
\[
 h(r,0),h(r,2),h(r+1,2),v(r-1,2),v(r,1),h(r+1,0).
\]
\item $h(R-4,0),h(R-4,2),v(R-4,1),h(R-3,0),h(R-3,2),$
$v(R-3,2),h(R-2,0),v(R-5,2)$.
\end{enumerate}
The counts sum to $2+(R-3)+2+6+3(R-8)+8=4R-9$.
Phase V is empty at $R=8$. Comparing the seed masks with the targets
column by column shows that these phases partition the host complement.
This also proves that every target is absent immediately before its event.

\paragraph{What the six phases do.}
Phase I starts the order. Phase II supplies the rightmost horizontal
link $h(r,3)$ in every middle row; these links will let witnesses return
along the right side while the left side is still incomplete. Phase III
completes the downward connections at the bottom. Phase IV fills the top
three rows and establishes the moving frontier. Phase V repeats the same
two-row advance, and Phase VI finishes the five rows at the bottom.

Here is the exact graph invariant behind that description. After IV,
rows $0,1,2$ are full, and row $3$ has all horizontal edges but lacks
only its downward edge in column $2$. In the notation $(\HH,\VV)$ this
frontier row is $(\htm f,\htm{1b})$. At an even Phase V index $r$, the
three changing rows are
\[
\begin{array}{c|cc}
\text{row}&\text{before}&\text{after the six additions}\\\hline
r-1&(\htm f,\htm{1b})&(\htm f,\htm{1f})\\
r&(\htm a,\htm{1d})&(\htm f,\htm{1f})\\
r+1&(\htm a,\htm{1b})&(\htm f,\htm{1b})
\end{array}
\]
All other rows are unchanged. Indeed the first and second targets add
horizontal bits $0,2$ in row $r$; the third adds bit $2$ in row $r+1$;
the next two add vertical bits $2$ in row $r-1$ and $1$ in row $r$;
the last adds horizontal bit $0$ in row $r+1$. This proves the displayed
transition directly and advances the pending frontier by two rows.
Induction therefore applies until that row is $R-5$. The remaining five
rows then have the state
\[
 (\htm f,\htm{1b}),\ (\htm a,\htm{1d}),\
 (\htm a,\htm{1b}),\ (\htm e,\htm{1f}),\ (\htm f,\htm0).
\]
The eight targets of VI fill exactly their missing edges. When $R=8$,
the frontier is already at row $3=R-5$, so no Phase V block is needed.
This invariant proves the graph-state transition, separately from
Hamilton-cycle legality.

\input{example_width5_phases}
\begin{figure}[tbp]\centering
\begin{minipage}{.28\linewidth}\centering
\setlength{\unitlength}{3.6mm}
\begin{picture}(6,13)
\put(1,12){\color{black}\linethickness{.55pt}\line(1,0){1}}%
\put(2,12){\color{black}\linethickness{.55pt}\line(1,0){1}}%
\put(4,12){\color{black}\linethickness{.55pt}\line(1,0){1}}%
\put(1,11){\color{black}\linethickness{.55pt}\line(1,0){1}}%
\put(1,10){\color{black}\linethickness{.55pt}\line(1,0){1}}%
\put(3,10){\color{black}\linethickness{.55pt}\line(1,0){1}}%
\put(1,9){\color{black}\linethickness{.55pt}\line(1,0){1}}%
\put(2,9){\color{black}\linethickness{.55pt}\line(1,0){1}}%
\put(3,9){\color{black}\linethickness{.55pt}\line(1,0){1}}%
\put(1,8){\color{red!75!black}\linethickness{1.4pt}\line(1,0){1}}%
\put(2,8){\color{black}\linethickness{.55pt}\line(1,0){1}}%
\put(2,7){\color{black}\linethickness{.55pt}\line(1,0){1}}%
\put(2,6){\color{black}\linethickness{.55pt}\line(1,0){1}}%
\put(2,5){\color{black}\linethickness{.55pt}\line(1,0){1}}%
\put(2,4){\color{black}\linethickness{.55pt}\line(1,0){1}}%
\put(2,3){\color{black}\linethickness{.55pt}\line(1,0){1}}%
\put(2,2){\color{black}\linethickness{.55pt}\line(1,0){1}}%
\put(3,2){\color{black}\linethickness{.55pt}\line(1,0){1}}%
\put(1,1){\color{black}\linethickness{.55pt}\line(1,0){1}}%
\put(2,1){\color{black}\linethickness{.55pt}\line(1,0){1}}%
\put(3,1){\color{black}\linethickness{.55pt}\line(1,0){1}}%
\put(4,1){\color{black}\linethickness{.55pt}\line(1,0){1}}%
\put(1,12){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(3,12){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(4,12){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(5,12){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(2,11){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(3,11){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(4,11){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(5,11){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(1,10){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(5,10){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(4,9){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(5,9){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(1,8){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(3,8){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(4,8){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(5,8){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(1,7){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(2,7){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(4,7){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(5,7){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(1,6){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(3,6){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(4,6){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(5,6){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(1,5){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(2,5){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(4,5){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(5,5){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(1,4){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(3,4){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(4,4){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(5,4){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(1,3){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(2,3){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(4,3){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(5,3){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(1,2){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(5,2){\color{black}\linethickness{.55pt}\line(0,-1){1}}%
\put(1,12){\circle*{.19}}%
\put(2,12){\circle*{.19}}%
\put(3,12){\circle*{.19}}%
\put(4,12){\circle*{.19}}%
\put(5,12){\circle*{.19}}%
\put(1,11){\circle*{.19}}%
\put(2,11){\circle*{.19}}%
\put(3,11){\circle*{.19}}%
\put(4,11){\circle*{.19}}%
\put(5,11){\circle*{.19}}%
\put(1,10){\circle*{.19}}%
\put(2,10){\circle*{.19}}%
\put(3,10){\circle*{.19}}%
\put(4,10){\circle*{.19}}%
\put(5,10){\circle*{.19}}%
\put(1,9){\circle*{.19}}%
\put(2,9){\circle*{.19}}%
\put(3,9){\circle*{.19}}%
\put(4,9){\circle*{.19}}%
\put(5,9){\circle*{.19}}%
\put(1,8){\circle*{.19}}%
\put(2,8){\circle*{.19}}%
\put(3,8){\circle*{.19}}%
\put(4,8){\circle*{.19}}%
\put(5,8){\circle*{.19}}%
\put(1,7){\circle*{.19}}%
\put(2,7){\circle*{.19}}%
\put(3,7){\circle*{.19}}%
\put(4,7){\circle*{.19}}%
\put(5,7){\circle*{.19}}%
\put(1,6){\circle*{.19}}%
\put(2,6){\circle*{.19}}%
\put(3,6){\circle*{.19}}%
\put(4,6){\circle*{.19}}%
\put(5,6){\circle*{.19}}%
\put(1,5){\circle*{.19}}%
\put(2,5){\circle*{.19}}%
\put(3,5){\circle*{.19}}%
\put(4,5){\circle*{.19}}%
\put(5,5){\circle*{.19}}%
\put(1,4){\circle*{.19}}%
\put(2,4){\circle*{.19}}%
\put(3,4){\circle*{.19}}%
\put(4,4){\circle*{.19}}%
\put(5,4){\circle*{.19}}%
\put(1,3){\circle*{.19}}%
\put(2,3){\circle*{.19}}%
\put(3,3){\circle*{.19}}%
\put(4,3){\circle*{.19}}%
\put(5,3){\circle*{.19}}%
\put(1,2){\circle*{.19}}%
\put(2,2){\circle*{.19}}%
\put(3,2){\circle*{.19}}%
\put(4,2){\circle*{.19}}%
\put(5,2){\circle*{.19}}%
\put(1,1){\circle*{.19}}%
\put(2,1){\circle*{.19}}%
\put(3,1){\circle*{.19}}%
\put(4,1){\circle*{.19}}%
\put(5,1){\circle*{.19}}%
\put(.1,11.85){\makebox(0,0)[r]{\tiny 0}}
\put(.1,0.85){\makebox(0,0)[r]{\tiny 11}}
\put(1,.2){\makebox(0,0){\tiny 0}}
\put(2,.2){\makebox(0,0){\tiny 1}}
\put(3,.2){\makebox(0,0){\tiny 2}}
\put(4,.2){\makebox(0,0){\tiny 3}}
\put(5,.2){\makebox(0,0){\tiny 4}}
\end{picture}
\end{minipage}\hfill
\begin{minipage}{.66\linewidth}
At $R=12$, immediately before $h(4,0)$, rows $0,1,2$ are full. Row $3$ is $(\htm f,\htm{1b})$; rows $4,5$ are $(\htm a,\htm{1d})$ and $(\htm a,\htm{1b})$. The red target joins columns $0,1$ in row $4$. Read the drawn cycle from $(0,0)$ in either direction: it visits all $60$ vertices and returns once. Removing the red edge gives a spanning path in the current graph. The next five additions complete the displayed three-row transition and place the same frontier at row $5$.
\end{minipage}
\caption{The first Phase V event on $12\times5$, with its complete witness. The same event is part of the moving-frontier grammar; the diagram illustrates its geometry rather than replacing the all-height proof.}\label{fig:five-twelve}
\end{figure}

Figure~\ref{fig:five-phases} supplies an actual witness for the first
event in each phase on $10\times5$. In each panel the black and red
edges together are one cycle through all vertices; the red edge is
absent just before the indicated event. Deleting it leaves a spanning
path already in the graph. The different routes explain why merely
filling a local face would not justify the order: each route must return
through the entire height. Figure~\ref{fig:five-twelve} works the first
repeated frontier step at $12\times5$ as well. The corresponding
finite grammar below proves that witnesses exist at every position of
the moving frontier, not just at these illustrated sizes.

The target-containing Hamilton witnesses have a finite specification.
For clarity, we explain both the graph-state and the connectivity parts
of this specification. A marked row letter is
$(\HH,\VV,\HH_{\rm req},\VV_{\rm req})$. The first two masks are the
post-target available edges; the latter two require the target edge.
Exactly one edge is required in the whole word. The distinction is
important: available edges may be chosen or omitted by a cycle, but
the restored edge must actually be chosen.

For example, the family for the first target $h(0,0)$ has
$R=8+2a$ and row word $PX^aQ$, where
\begin{align*}
 \mathcal P&=((\htm f,\htm{1d})^*,(\htm f,\htm{1e}),(\htm1,\htm{1d})),\\
 \mathcal X&=((\htm2,\htm{1b}),(\htm2,\htm{1d})),\\
 \mathcal Q&=((\htm2,\htm{1b}),(\htm2,\htm{1d}),(\htm2,\htm{1b}),
       (\htm6,\htm{13}),(\htm f,\htm0)).
\end{align*}
The star requires the leftmost horizontal edge in the first row.
All other required masks are zero. There are $3+2a+5$ rows, and
the available graph is precisely the printed seed plus $h(0,0)$.
This example explains what a family specifies; the argument below
proves the existence of a target-containing Hamilton cycle for all
its exponents, as well as for the remaining families.

The 29 printed families in \htm{proof\_notes/width5\_uniform.md}
and \nolinkurl{independent_uniform/data/GRAMMARS.json} have the form
\begin{equation}\label{eq:grammar}
 \mathcal P \mathcal X^a \mathcal Q \mathcal Y^b \mathcal Z,\qquad a,b\ge0,
\end{equation}
where one-parameter families have $\mathcal Y$ empty. They specify the height,
target row, kind, column and event time by affine formulas. The
families partition all events, rather than selecting some promising
events from a search. The six families bulk0--bulk5 cover the six Phase V
targets, and tail0--tail7 cover the eight Phase VI targets.

For each explicitly specified row and each repeated copy, the availability formula
is derived from the seed and the preceding targets. A row in the
$t$th copy of $\mathcal X$ is covered by substituting $a=t+1+s$, with $t,s\ge0$;
the analogous substitution treats $\mathcal Y$. Every available and required
mask bit, word length, target absence and parameter endpoint is checked
as an affine identity or sign condition on this full domain.
The parameter domain is partitioned into finitely many cases on which
these affine comparisons have fixed signs. The proof that these cases
cover the entire domain uses a scaled variant of the width-six
reduction. Write $x$ for the single variable that survives in a residual
atom: it is the relevant $a$ or $b$, or the repeated-copy variable
$t$ or $s$ after the substitution above. Each of the eight residual
atoms has the form $c_0+px$, with $|p|=2$ and $|c_0|\le4$. The scaled one-variable
criterion $|c_0|<|p|K$ ensures that replacing $x$ by $\min(x,K)$
preserves its sign: beyond $K$, the linear term already determines the
sign. At $K=3$ we have $|c_0|\le4<2\cdot3$, so this criterion applies
to every residual atom. All 6,071 obligations are covered by 7,401 exact
truth evaluations on the complete cells. For each obligation, test zero
and the nonnegative integers $\lfloor-c_0/p\rfloor$ and
$\lfloor-c_0/p\rfloor+1$ for its nonconstant atoms, removing duplicates.
The test sets have sizes one, two, three and four in 5,427, 98, 406 and
140 cases, respectively; summing their sizes gives 7,401.
This is not a sample of
parameter values. The independent
implementation instead derives exact one-variable breakpoints,
including the infinite final ray. It reconstructs all 29 printed
families and their 6,071 obligations.

The connectivity check is dynamic programming on partial paths,
which we describe before using its finite-state form. Process the
grid from top to bottom. Every processed vertex already has its two
chosen cycle edges; the still open paths end at the cut to the next
row. A \emph{port} is one of those open ends, labelled by its column.
Record which ends belong to the same path. For example, $(01)(34)$
means one path joins columns $0$ and $1$ and another joins columns $3$ and $4$;
it does not assert that those paths are single horizontal edges.
This matching is the information needed to decide whether a new row
joins paths or closes a component.

For connectivity, retain this complete matching of frontier ports through
the processed vertex-disjoint paths. A row tries every horizontal edge
subset, determines outgoing edges by degree two, and keeps only the
matching obtained from path components. A closed component is forbidden
before the last row: its vertices already have degree two, so it
could never join any vertices processed later. At the last row there must be one connected cycle
and no outgoing port. Virtual edges representing old paths are distinct
from any parallel real row edge. Induction proves that this transition
rule is sound and complete for spanning Hamilton cycles. Marked edges
must be used, so an old Hamilton cycle is not mistaken for a witness
to an unrelated restoration.

Each fixed word acts deterministically on subsets of this finite state
set. First apply $\mathcal P$ to the empty-prefix state. Starting from
the resulting reachable-state set, iterate the action of $\mathcal X$
until a subset repeats. This exact orbit covers every $a\ge0$.
For each orbit subset, apply $\mathcal Q$, compute the full $\mathcal Y$ orbit, and then
apply $\mathcal Z$. The finite certificate verifies acceptance for every pair
of orbit positions in all 29 families. This proves a marked Hamilton
witness at every event of~\eqref{eq:grammar}, not merely at a finite
range of heights. The independent check expands each virtual path
before checking connectivity and compares the complete subset orbits.

Thus all displayed events are legal. The first witness minus its target
is a spanning path in the seed, proving connectedness. The top-left
degree-one corner proves Hamilton-freeness. The separate 15-step
$6\times5$ certificate supplies $R=6$. This proves the upper assertion
in Theorem~\ref{thm:five}; its lower assertion follows from
Lemma~\ref{lem:fourrelations} with the appropriate area parity.

\section{Exact finite width-five exclusions}\label{sec:finitefive}

The four finite values require an argument beyond the span bound.
We describe the normalization, the exact finite universe and the
exhaustive obstruction test.

\begin{lemma}[Stopping criterion]\label{lem:stop}
A nonempty edge set $T$ is Hamilton stopping if and only if no Hamilton
cycle has singleton intersection with $T$. Any completing seed meets
every such $T$.
\end{lemma}
\begin{proof}
If a seed misses $T$, its first restoration from $T$ would have a
Hamilton witness meeting $T$ in that one edge, a contradiction.
The singleton condition is exactly the stated definition.
\end{proof}

If an $(N+3)$-edge seed $S$ completed, its first witness $C$ and first
edge $e$ would satisfy
\begin{equation}\label{eq:fourchord}
 S+e=C\cup X,\qquad X\subseteq E(G)\setminus C,\quad |X|=4.
\end{equation}
A \emph{chord relative to $C$} means any host edge outside $C$; it need not be a geometric diagonal.
This includes every first gap and every seed, with no preferred chord
architecture. A stopping set disjoint from $C$ must be hit by $X$.
At heights six and eight, the finite certificates give, for every
reflection representative $C$, a family of such stopping sets with
no four-edge transversal. Each stopping condition is checked against
the entire regenerated Hamilton universe. A complete hitting recursion
branches on every edge of an unhit stopping set, reducing the remaining
budget. Memoization uses only the whole unhit family and the budget.
Every possible transversal is covered, so all these branches fail.

At heights ten and twelve, geometry reduces the necessary hitting
instances further. We give the reason for the reduction. Regard the
regions of $C\cup X$ as components of unit faces joined across absent
primal edges, including the exterior. There are five bounded regions: $C\cup X$ is connected, with
$N$ vertices and $N+4$ edges, so Euler's formula gives six faces
including the exterior. Every Hamilton cycle encloses each corner face,
because it uses both edges at that corner vertex. The four corner faces
must already be in different regions: at a
first later edge splitting two corners, both resulting regions would
have inside coefficient one for its witness, while a cycle edge must
separate coefficients zero and one. Here an inside coefficient is $1$ on faces enclosed by the witnessing
Hamilton cycle and $0$ outside. Across any other missing edge the
coefficient is constant, because that edge is not in the witness.
The new cycle edge must separate inside from outside, giving the
contradiction. This explains why corner separation is required
before the finite hitting test is run.

There is therefore one bounded region containing no corner face.
Let its area be $\beta_0>0$. We show that $\beta_0=1$ by following what a legal
restoration can do to face areas. This is the invariant that makes
the finite reduction possible.

At any later stage, call a bounded region \emph{free} if it contains
no corner face. Let $\kappa$ be the sum of the four corner-region areas,
let $a_1,\ldots,a_t$ be the free-region areas, and put $q=N/2-1-\kappa$.
A Hamilton cycle already contained in the current graph has constant
inside coefficient on each current region. It encloses all four
corner regions and a selection of free regions, so its fixed area gives
\[
 q=\sum_{j\in J}a_j
\]
for an appropriate subset $J$. Such a contained cycle exists at every
stage because the first cycle $C$ remains present. At the initial graph
$C\cup X$,
there is only one free region, of area $\beta_0$. Applying this observation
to $C$ itself gives $q=0$ or $q=\beta_0$.

We claim that every free-region area and $q$ remain divisible by $\beta_0$.
An added edge splits one region into two. Across this new witness
edge the inside coefficient changes from $0$ to $1$. Let $u$ denote the
sum of the other free regions selected by that witness; it is a sum
of \emph{old} free areas. There are three possible kinds of split:
\begin{center}\small
\begin{tabular}{lll}\toprule
Region split & Area equation for the witness & New free area\\\midrule
Corner region, cutting off area $s$ & $N/2-1=\kappa-s+u$ & $s=u-q$\\
Exterior, cutting off area $s$ & $N/2-1=\kappa+s+u$ & $s=q-u$\\
Free region of area $a$, inside child $s$ & $N/2-1=\kappa+s+u$ & $s=q-u$, $a-s$\\
\bottomrule\end{tabular}
\end{center}
In the first row the corner child is inside, so the cut-off free
child is outside. The new corner-area sum is $\kappa-s$, and hence the
new value of $q$ is $q+s=u$. In the other two rows $\kappa$ and $q$ are
unchanged. Every displayed new free area and every new $q$ is thus
divisible by $\beta_0$ if the old ones are. This proves the induction.
At the full grid, a noncorner unit face is a free region of area $1$,
so $\beta_0$ divides $1$ and $\beta_0=1$. Thus every possible completing seed must
have the separated-corner/unit-free-face form used in the finite
exclusions. The argument supplies a necessary condition; it does
not claim that every graph of this form completes.

For a first witness $C$, its non-cycle dual edges form two trees,
one on the inside faces and one containing the exterior. Choose the
noncorner unit square $f_*$ that is to be isolated. Every incident
non-cycle dual edge must belong to $X$, and $X$ must hit all six
dual-tree paths between pairs of corner roots. With four deleted
edges these conditions express exactly the necessary geometric form.
They are not a sufficient saturation test.

A \emph{rooted chart} fixes a representative $C$ under the two
coordinate reflections and a designated isolated noncorner face $f_*$.
It carries the mandatory chord edges and corner-path hitting constraints
just described. Different charts may describe the same seed.
The exact census and finite exclusion sizes are:
\begin{center}\small
\begin{tabular}{rrrr}\toprule
Height&Hamilton cycles&Reflection representatives&Rooted charts\\\midrule
6&154&44&\multicolumn{1}{l}{all four-chord choices}\\
8&1,696&441&\multicolumn{1}{l}{all four-chord choices}\\
10&18,684&4,731&151,392\\
12&205,832&51,645&2,065,800\\\bottomrule
\end{tabular}
\end{center}
Only the two coordinate reflections are used, with exact orbit coverage
checked against the complete universe. For each ten- or twelve-row chart,
the prescribed geometric edges and the stopping sets disjoint from $C$
give a hitting instance of budget four. The complete recursion excludes
every chart. The twelve-row certificate has 3,692 individually verified
stopping sets. These numbers describe finite coverage, not counts of
distinct seeds or iterations over all possible seeds.

The independent row-state rule enumerates the complete Hamilton language.
A vertex-path enumeration gives a separate representation check where
recorded; no partial enumeration is credited as a complete universe.
All edge arithmetic and hitting predicates are exact. The checker rejects
an omitted universe cycle, a false stopping set, a missing constraint and
a disconnected spanning two-factor presented as a Hamilton witness.

The positive certificates have sizes and ranks
\begin{center}\small
\begin{tabular}{rrrrr}\toprule
$R$&Seed&Restorations&Full span rank&Chronological rank\\\midrule
6&34&15&16&15\\8&44&23&24&23\\
10&54&31&32&31\\12&64&39&40&39\\\bottomrule
\end{tabular}
\end{center}
The general lower bound excludes smaller seeds, and the exhaustive
four-chord refutations exclude size $5R+3$. These complete the proof of
Theorem~\ref{thm:five}. An additional Hamilton cycle extends each
optimal chronological list to a full-span basis; it is not an extra
legal restoration.

\subsection{An exact closure algorithm}\label{subsec:core}

The same row matching has a useful full-grid interpretation. For a
current missing set $T$, give its edges cost one and other edges cost
zero. At each matching state retain a flag for a zero-cost prefix and
the union of labels of all one-cost prefixes. A transition using no
missing edge propagates both. One using precisely $e\in T$ propagates
label $e$ only from a zero-cost prefix. A transition using at least
two missing edges is discarded. Unions are taken only at the same
\emph{complete} matching state. The final labels are exactly the
currently legal Hamilton targets, by soundness and completeness of
the path-state rule.

The following monotonicity argument applies to weak saturation in any
host graph; the matching-state implementation above is specific to
width five. Remove all those labels and repeat. Simultaneous removals may be
performed in any sequential order, because an already legal witness
stays legal when more edges are added. At termination the remaining
set is stopping or empty. Every stopping subset of the original $T$
survives: its first removed edge would have had a forbidden singleton
witness on that subset. Thus the remainder is the unique largest
stopping subset of $T$, and its complement is the exact closure.
This proves the closure assertion for even $R\ge4$. Labels are bit sets whose length
grows with $R$; a constant number of matching states is not a claim
of constant bit complexity.

\section{Boundary-indistinguishable failed seeds}\label{sec:capfive}

For even $R=6+2k$, encode a row by hexadecimal $\HH/\VV$ and define
\begin{align*}
 \Gamma_R&=(\htm f/\htm{13})(\htm6/\htm{1b})
       [ (\htm4/\htm{17})(\htm4/\htm{1b})]^k
       (\htm3/\htm{1d})(\htm a/\htm{07})(\htm e/\htm{13})(\htm f/\htm{00}),\\
 C_R^{(0)}&=(\htm f/\htm{11})(\htm6/\htm{1b})
       [ (\htm4/\htm{17})(\htm4/\htm{1b})]^k
       (\htm2/\htm{1d})(\htm a/\htm{03})(\htm e/\htm{11})(\htm f/\htm{00}),\\
 C_R^{(2)}&=(\htm f/\htm{11})(\htm6/\htm{1b})
       [ (\htm4/\htm{17})(\htm4/\htm{1b})]^k
       (\htm2/\htm{1d})(\htm9/\htm{06})(\htm d/\htm{11})(\htm f/\htm{00}).
\end{align*}
These are edge-state words; $C_R^{(0)},C_R^{(2)}$ are cycles. Their matching-state
prefixes and periodic pair return to the same matching, and their
suffixes close one component. Hence this assertion holds for every
$k\ge0$. Set $e_0=h(0,0)$, $S_R=\Gamma_R-e_0$, and
$T_R=E(G(R,5))\setminus \Gamma_R$. Direct counting gives
\[
 |\Gamma_R|=5R+4,\quad |S_R|=5R+3,\quad |T_R|=4R-9.
\]
$C_R^{(0)}-e_0$ is a spanning path contained in $S_R$, and $(0,0)$ has
degree one in $S_R$.

\subsection{Closedness and the one-edge repair obstruction}

Let $a_j$ be the number of Hamilton cycles using exactly $j$ edges
of $T_R$, and form the generating polynomial $\sum_j a_jy^j$ in
$\mathbb Z[y]$. Thus $a_0$ counts cycles already contained in $\Gamma_R$,
and $a_1$ counts cycles that could restore a missing edge. These are
ordinary nonnegative integer counts, not coefficients modulo two.
Reduction modulo $y^t$ below simply discards terms of degree at least $t$.
Weight edges of $T_R$ by $y$ and other edges by one. The same path
dynamic program computes this polynomial, while retaining only the
costs needed for the argument.
For its cost masks put
\[
 \mathsf p=(\htm0/\htm{0c})(\htm9/\htm{04}),\quad
 \mathsf x=(\htm b/\htm{08})(\htm b/\htm{04}),\quad
 \mathsf z=(\htm c/\htm{02})(\htm5/\htm{18})(\htm1/\htm{0c})(\htm0/\htm{00}).
\]
At cutoff one the prefix vector is the sum of four states
\[
 u_1=((01),1),\quad u_2=((01)(34),1),\quad
 u_3=((04)(13),0),\quad u_4=((34),1),
\]
where the second coordinate is cost. In the next identities we discard
all states of cost at least two, equivalently working modulo $y^2$.
The exact transition identities in this truncated space are
\[
 u_1\mathsf x=0,\quad u_2\mathsf x=u_2,\quad
 u_3\mathsf x=u_1+u_3+u_4,\quad u_4\mathsf x=0.
\]
In these expressions, $0$ means no surviving partial path state of cost
at most one,
and addition records all alternatives with their integer multiplicities.
The four displayed identities show directly that
\[
 (u_1+u_2+u_3+u_4)\mathsf x
 =u_2+(u_1+u_3+u_4)=u_1+u_2+u_3+u_4.
\]
The prefix distribution is therefore unchanged by every repeated
two-row block. The suffix accepts once from $u_3$ and never
from the other three. Thus the full generating polynomial is
$1+0y\pmod {y^2}$ for every $k\ge0$. The graph $\Gamma_R$ contains exactly
the cycle $C_R^{(0)}$ and is closed. Its known cycle restores $e_0$ from
$S_R$; no other first target can work, since that would give a
singleton intersection with $T_R$.

At cutoff two we instead work modulo $y^3$, so the cost-two states
must also be kept. Put
\[
 \eta=((01)(34),2),\quad \omega=((03)(12),2),\quad
 \varepsilon_1=((03),2),\quad \varepsilon_2=((14)(23),2).
\]
The complete transfers from the states that occur are
\[
\begin{array}{c|c@{\qquad}c|c}
\text{state}&\text{after }\mathsf x&\text{state}&\text{after }\mathsf x\\\hline
u_1&\eta&u_2&u_2\\
u_3&u_1+u_3+u_4+\eta+\omega&u_4&\eta\\
\eta&\eta&\omega&0\\
\varepsilon_1&0&\varepsilon_2&0
\end{array}
\]
Thus, for $\rho=u_1+u_2+u_3+u_4+\omega$,
\[
 \rho\mathsf x=\rho+3\eta,\qquad \eta\mathsf x=\eta.
\]
After the first two rows, before any repeated block, the complete prefix
vector modulo $y^3$ is $\rho+\eta+\varepsilon_1+\varepsilon_2$. The two
$\varepsilon$ states vanish after the first block, leaving $\rho+4\eta$.
Induction therefore gives $\rho+(3k+1)\eta$ for every $k\ge1$.
In particular its cost-two part is $(3k+1)\eta+\omega$. The growing
$\eta$ coefficient will not contribute to a completed cycle at this
cutoff, because the suffix rejects $\eta$.
The fixed four-row suffix has the following exact accepting values
modulo $y^3$:
\[
 u_3\mathsf z=1+y^2,\qquad \varepsilon_2\mathsf z=y^2,
 \qquad s\mathsf z=0
 \quad(s\in\{u_1,u_2,u_4,\eta,\omega,\varepsilon_1\}).
\]
For $k\ge1$ this gives $1+0y+y^2\pmod {y^3}$.
At $k=0$, only the extra initial state $\varepsilon_2$ contributes
another $y^2$, giving $1+0y+2y^2\pmod {y^3}$.
This identifies the exceptional six-row case explicitly. For $k\ge1$ the single
degree-two cycle is $C_R^{(2)}$, and
\[
 C_R^{(2)}\setminus \Gamma_R=\{a_R,b_R\},\qquad
 a_R=h(R-3,0),\quad b_R=h(R-2,0).
\]
Let $\mathsf z'$ be the reduced-cost suffix
$(\htm c/\htm{02})(\htm4/\htm{18})(\htm0/\htm{0c})(\htm0/\htm{00})$.
The prefix and repeated block are unchanged. Modulo $y^2$, the prefix
after any number of blocks is still $u_1+u_2+u_3+u_4$, and
\[
 u_3\mathsf z'=2,\qquad
 u_1\mathsf z'=u_2\mathsf z'=u_4\mathsf z'=0\pmod {y^2}.
\]
The two constant terms are $C_R^{(0)}$ and $C_R^{(2)}$. Thus the
generating polynomial is $2+0y\pmod {y^2}$, proving that
$T_R\setminus\{a_R,b_R\}$ is also stopping.

Write $\cl(S)$ for the edge set obtained by legal restorations until
none remains. This is independent of restoration order by the
monotonicity argument in Section~\ref{subsec:core}.
Consequently, for every even $R\ge8$ and missing edge $g$,
\[
 \cl(S_R+g)=
 \begin{cases}
 \Gamma_R,&g=e_0,\\
 \Gamma_R+\{a_R,b_R\},&g\in\{a_R,b_R\},\\
 \Gamma_R+g,&\text{otherwise}.
 \end{cases}
\]
The cycle $C_R^{(2)}$ restores the mate of $a_R$ or $b_R$ after $e_0$.
Before $e_0$, neither $C_R^{(0)}$ nor $C_R^{(2)}$ is available.
A cycle meeting $T_R\setminus\{g\}$ in one edge meets $T_R$ either
in one edge, excluded by $a_1=0$, or in two edges including $g$.
The latter cycle must be $C_R^{(2)}$, so $g\in\{a_R,b_R\}$.
After its mate is restored, the reduced stopping set just proved
prevents any further restoration. These observations exhaust the
displayed alternatives. Each displayed closure
is proper. The two-edge uniqueness fails at $R=6$, which is why the
repair assertion starts at $R=8$.

\subsection{What the caps see}

The top cap consists of horizontal and outgoing vertical edges in
rows $0,1,2,3$; the bottom cap is its image under
$(r,c)\mapsto(R-1-r,c)$. Each
has $36$ edges: $16$ horizontal edges and $20$ vertical edges, including
the five edges leaving its fourth row. The latter are boundary
attachments; a cap is an edge support, not an induced four-row
subgraph. Reflecting the graph carries the chosen orientation
of the lower attachment with it. We project full Hamilton cycles
onto these supports, meaning that we retain only the edges belonging
to the chosen support. The aim is to distinguish what these boundary
data can certify from what they cannot detect in the interior.

There are 140 ordinary four-row prefix patterns and twelve endpoint
matchings. To see that every pattern extends at every even $R\ge6$,
let $\mathcal A_1$ be the states admitting a final row and let $\operatorname{Pre}$
be ordinary-row preimage. Exact regeneration gives
$|\mathcal A_1|=3$, $|\mathcal A_2|=13$ for $\mathcal A_2=\operatorname{Pre}(\mathcal A_1)$, and
\[
 \operatorname{Pre}^2(\mathcal A_2)=\mathcal A_2.
\]
All twelve cap endpoint states belong to $\mathcal A_2$. This proves every
even-length suffix, not only a maximum tested length.

Two cap endpoint matchings join to one cycle precisely when their
port sets agree and their matching union is connected. Equality of
port sets alone would allow several disjoint cycles. There is an
explicit two-row return word at each of the twelve states and a
four-row bridge for each of the 144 ordered state pairs. Their
explicit path checks imply that every pair of cap patterns extends
at every $R=12+2k$: repeat the first state's return word $k$ times
and append its four-row bridge. The converse is restriction of a
Hamilton cycle. The joint projection is therefore the full product
of $140$ patterns with itself. At $R=8$ and $R=10$ the exact joint
relations instead have 1,696 and 17,200 pairs. The last failure of
independence occurs at $R=10$.

A \emph{projected restoration} of $e$ means that a full Hamilton
cycle meets the currently missing \emph{cap-supported} edge set in
exactly $e$. The cycle may also use missing edges outside that support.
This is the precise rule used in the following projection argument.

For the fixed caps of $\Gamma_R$, the projected rule completes the top
cap in thirteen additions and the bottom cap in eleven. Their
explicit target/pattern certificates depend only on these fixed
cap words. Starting from $S_R$, first restore $e_0$ in the top
projection using $C_R^{(0)}$. At $R\ge12$, during the top completion
choose the bottom pattern of $C_R^{(0)}$, which is already available;
then use the top pattern of $C_R^{(0)}$ during the bottom completion.
Every chosen pair extends by the product theorem. At $R=10$ a
separate 25-step projection certificate uses the actual 17,200-pair
relation instead of the false product assertion.

Suppose a nonempty stopping set supported on the union of the caps
were disjoint from $S_R$. The first projected restoration of one
of its edges would give a full Hamilton cycle whose intersection
with that set is a singleton. This contradicts stopping. Thus
$S_R$ hits every such set, proving Theorem~\ref{thm:caps}.
These are projected steps: their global extensions may need missing
middle edges. They are not claimed to be legal full-grid restorations.
At $R=8$ the caps cover the whole host, and only individual-cap
invisibility, not the joint assertion, is valid.

\section{Movable interior obstructions}\label{sec:interior}

The cap obstruction identifies a need for interior information. The
following explicit example detects the failed family above. It also
illustrates why the row parity in a local certificate is substantive.

\begin{proposition}[Interior stopping sets]\label{prop:moving}
Let $R\ge8$ be even and let $r$ be odd with $3\le r\le R-5$. Put
\begin{align*}
 T^A_r=\{&h(r,0),h(r,3),h(r+1,2),h(r+2,2),\\
       &v(r,2),v(r+2,3),v(r+2,4)\},\\
 T^B_r&=(T^A_r\setminus\{h(r,3)\})\cup\{h(r+1,3)\}.
\end{align*}
Both are avoidable inclusion-minimal Hamilton stopping sets. At
$r=R-5$ they are disjoint from $\Gamma_R$.
\end{proposition}
\begin{proof}
Project onto the horizontal and outgoing vertical edges of $w$
successive rows. The exact matching transfer shows that, when
$r\ge2$ and $R-r-w\ge2$, this language depends only on $w$ and
$r\bmod2$. Specifically the two eventual prefix-state sets and
the two suffix preimage sets alternate under one ordinary row,
with their equality checked as complete finite sets. Each admitted
band word therefore has an actual prefix and suffix of every
required compatible length. Joining them proves realizability at
every allowed placement.

For $w=3$ there are 310 patterns of each start parity. The two
displayed masks meet no odd-start pattern once; each has an avoiding
pattern, and every nonempty proper subset has a singleton pattern.
The explicit finite certificates check all those subsets, rather
than only one-edge deletions. Projection extends these properties
to every stated $R,r$. Substituting $r=R-5$ in the three periodic
row classes of $\Gamma_R$ proves disjointness. Even-start placements
have explicit singleton counterexamples; they are excluded.
\end{proof}

The broader small-support census and other retained interior templates
are not needed for the principal theorems of this paper. Their
verification records remain available in the investigation; they are
not promoted into an all-support obstruction classification here.

\section{Scope, further extensions, and assurance}\label{sec:assurance}

\paragraph{Scope and further directions.}
Theorem~\ref{thm:even} classifies even-by-even rectangles, including
the ladder branch. Theorem~\ref{thm:narrow} additionally covers all
integer heights in widths four and six. Width five has the exact
values in Theorem~\ref{thm:five} and a uniform one-edge interval.
For even $R\ge14$, deciding whether $H(R,5)$ is $5R+3$ or $5R+4$
remains open. The cap counterexamples do not decide that question.
A uniform extra-edge lower bound, or a sharp-size positive
construction, would extend this work. Larger boundary supports
combined with interior state information are another natural direction.

\paragraph{Dependencies, coverage and trust base.}
The ordinary-seed lower bounds and the finite-to-universal arguments
are explained in the paper. Explicit finite sources, complete conditions on paths
and encoded graph states, full finite exclusion inputs, independently
written checking programs and detailed proof notes are supplied in
the accompanying support archive. The claim/dependency matrix records
the exact coverage of each component under AIM-R v2.5~\cite{AIMR}.
The mechanical coverage includes the correspondence between transfer
states and ordinary path systems, the reduction of arbitrary competing
seeds to the finite width-five exclusion domains, and the actual edge
states of the repeated width-five and width-six constructions.
General implications have kernel-checked Lean proofs; the required
finite cycle banks, exclusion computations and boundary certificates
are verified separately by exact computation. Thus the verification
uses a combined route, rather than asserting that every finite input
was evaluated inside Lean. The subordinate report identifies the
checked statements, finite inputs and their correspondence to this paper.
At the stated scopes, the results use the combined mechanical
verification route of Section~2 of AIM-R. The claim-specific assurance
record distinguishes that coverage from the review record and the
author's release decision.

\paragraph{AI assistance and human assessment.}
AI systems contributed substantive mathematics, software, proof
examination, literature assessment and exposition. Robert Barritz
directed the research and controls release and corrections. No
qualified-human mathematical examination is credited. Recorded AI
reviews are distinguished from exact computation, certificate
checking and formal-kernel verification. The intended specialist's
route is the mathematical mechanism and inspectable evidence given
here and in the directly accompanying proof notes; an actual human
specialist readability assessment has not been recorded.

\paragraph{Reproducibility, reuse and correction.}
The archive \nolinkurl{GRID_EVEN_HAMILTON_WIDTH5_PUBLIC_SUPPORT_V1.zip}
provides the finite sources and mathematical proof notes, the Version 1
\emph{Verification and Reproducibility Report}, exact claim and
dependency records, source identities, finite inputs and reproduction
instructions. The restoration and checking programs use the Python
standard library; discovery solvers are not needed to verify positive
certificates. Formal sources identify their own pinned Lean/Mathlib
trust base. New author material is offered under CC0 1.0; cited and
third-party material retains its original rights. Corrections can
be reported at \url{https://tally.so/r/XxVr7O}. Released editions
will be preserved and any substantive correction linked to the
affected version.

\end{document}